\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Exact and approximate jump locality in KMS-symmetric Ising dynamics},pdfauthor={Mark Gladden},pdfsubject={C116 / D53-0079a; retained findings through DRE24}}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}{Proposition}

\theoremstyle{remark}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\Ree}{Re}
\DeclareMathOperator{\Imm}{Im}

\newcommand{\ii}{\mathrm{i}}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\newcommand{\cL}{\mathcal L}
\newcommand{\cC}{\mathcal C}
\newcommand{\cR}{\mathcal R}
\newcommand{\cV}{\mathcal V}
\newcommand{\op}{\mathrm{op}}
\newcommand{\pauli}{\mathrm{P},1}
\newcommand{\ket}[1]{\lvert #1\rangle}

\newcommand{\vket}[1]{\lvert #1\rangle\!\rangle}
\newcommand{\vbra}[1]{\langle\!\langle #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{Exact and approximate jump locality in\ KMS-symmetric Ising dynamics}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{6 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
How local can the complete jump operators of an exactly thermalizing quantum Markov generator be? For a finite open transverse-field Ising chain with every field and bond nonzero, we prove that the smallest possible maximal jump-interval length is $\lfloor N/2\rfloor+1$, both for nonzero Kubo--Martin--Schwinger (KMS) symmetric generators and for primitive KMS-symmetric generators on the full spin algebra. A single jump attains the threshold; its canonical coherent correction is unrestricted in support. Exact support, however, does not measure the size of nonlocal noise. For the normalized, modularly dressed independent onsite-Pauli source, the conventional diamond distance to strength-one noise admitting complete $r$-site Kraus operators is $\Theta_{N,r}(\theta^{2r-2}\epsilon^r)$ for $2\le r<N$ and $\theta\le1/(8N)$, where the field scale is one and $0<\epsilon\le1/4$. At range three, allowing arbitrary real positive-semidefinite seed covariances cannot improve the order $\theta^4\epsilon^3$ subject to a prescribed full-spin gap of order $1/N$. The matching bounds have size-independent prefactors on the sufficient window $\theta\le1/(2^{32}N^5)$. Modular support constraints and positive Choi covariances give the obstructions; explicit positive local approximations give the upper bounds. The approximating noise need not preserve the Gibbs state, so these distance results are not thermal-sampling guarantees.
\end{abstract}
\vspace{0.5em}
]
\section{Introduction}
A local Hamiltonian need not admit an exactly reversible quantum Markov generator with equally local jumps. Imaginary-time dressing of a local seed can produce tails. The question is not only whether a displayed jump has such tails: a different Kraus representation might remove them. We study both the smallest possible \emph{exact} support of complete jumps and the representation-independent cost of approximating a specified noise map by shorter jumps.

For an open transverse-field Ising chain with every field and bond nonzero, the exact threshold is just beyond half the chain, at every finite positive inverse temperature. It is attained by a single jump and its canonical coherent correction. This is an existence and impossibility result with unrestricted coherent term, not a uniform relaxation-rate bound. We then fix the total centered noise strength and ask how much of a modularly dressed onsite-Pauli source remains intrinsically nonlocal. For the independent source, the range-$r$ distance has joint order $\theta^{2r-2}\epsilon^r$. At range three, positivity and a prescribed full-spin rate prevent arbitrary real seed correlations from improving that order. These are the three results summarized in Table~\ref{tab:scope}.

Their quantifiers matter. The exact theorem ranges over \emph{all} globally KMS-symmetric generators with the stipulated jump support. The approximation theorems fix a source or source family, but compare its noise with \emph{every} centered, strength-one completely positive map admitting the required interval-local Kraus representation. Already at $N=5$, a primitive range-three KMS generator exists, while the specified baseline noise has strictly positive distance from range-three noise. There is no contradiction: existence of one local generator does not give a local representation of another generator's noise. Small noise distance, in turn, need not preserve exact thermal symmetry.

\paragraph{Relation to existing constructions.}
Fagnola and Umanit\`a develop the structural theory of KMS-symmetric quantum Markov semigroups~\cite{FagnolaUmanita}; Amorim and Carlen identify the associated positive-map structure~\cite{AmorimCarlen}. Ding, Li, and Lin give explicit jump constructions and a coherent completion~\cite{DingLiLin}. We use that construction. Chen, Kastoryano, and Gily\'en construct efficiently implementable, exactly detailed-balanced samplers with quasi-local jumps~\cite{ChenKastoryanoGilyen}. Our additional resource question is the compact spin interval of a \emph{complete} jump, including optimization over its representation, rather than the existence of a dressed or filtered sampler.

Hahn, Sweke, Deshpande, and Shtanko analyze spatial truncation and simulation of quasi-local thermal dynamics~\cite{HahnEtAl}. Kim studies quasi-local block heat-bath dynamics~\cite{Kim}, and Chen and Ding study rapid mixing of one-dimensional KMS samplers beyond a gap-only analysis~\cite{ChenDing}. These results concern dynamics and sampling, not the intrinsic distance of a fixed CP noise map to our interval-local cone. A local seed or block label does not imply compact support of the final exact Kraus operator. Conversely, our noise comparators are not required to preserve the Gibbs state.

Yi, Takahashi, and Zhou study modular-annihilator parents and free-fermion spectral design~\cite{YiEtAl}. Their parent-gap-to-norm objective and additional conditions for a parent to define a Lindbladian differ from our fixed centered noise strength. Other physical locality restrictions also matter: Tupkary et al. impose local conservation laws~\cite{TupkaryEtAl}; Carlen, Huse, and Lebowitz restrict boundary dissipation and coherent dynamics~\cite{CarlenHuseLebowitz}; Scandi and Alhambra derive quasi-local KMS dynamics from a microscopic bath, with Hamiltonian renormalization~\cite{ScandiAlhambra}. The freely completed coherent term allowed here is not a microscopic bath model.

\section{Dynamics, locality, and normalization}\label{sec:model}
\subsection{Exact KMS symmetry and complete jumps}
Let $\mathcal H_N=(\C^2)^{\otimes N}$, $d=2^N$, and $\tau(A)=\Tr(A)/d$. The target Hamiltonian is
\begin{equation}\label{eq:ising}
 H=\sum_{j=1}^N h_jZ_j+\sum_{j=1}^{N-1}J_jX_jX_{j+1},
 \qquad h_j,J_j\ne0.
\end{equation}
All coefficients are real, the boundary is open, and $\beta>0$ is finite. Write $M=e^{-\beta H/2}$ and $\sigma=M^2/\Tr(M^2)$. We use the Heisenberg generator
\begin{equation}\label{eq:GKSL}
 \begin{aligned}
 \cL(A)&=\ii[G,A]+\sum_a L_a^\dagger A L_a-\tfrac12\{Q,A\},\\
 Q&=\sum_a L_a^\dagger L_a.
 \end{aligned}
\end{equation}
where $G=G^\dagger$. KMS symmetry means self-adjointness for
\begin{equation}\label{eq:kms}
 \langle A,B\rangle_\sigma
 =\Tr(\sigma^{1/2}A^\dagger\sigma^{1/2}B).
\end{equation}
It is a condition on the whole generator, not on its separate summands, and is not GNS detailed balance. Since $\cL(I)=0$, it implies stationarity of $\sigma$.

A complete jump has range at most $r$ when it is an operator on at most $r$ consecutive sites tensored with the identity on their complement. The entire operator must fit one interval; imposing that condition separately on its Pauli summands is weaker. Figure~\ref{fig:complete-support} illustrates why splitting a coherent sum into separate jumps changes the noise map. We use the ordinary-trace gauge $\tau(L_a)=0$: subtracting scalar parts preserves support and can be absorbed into $G$. The coherent term is otherwise unrestricted and need not equal $H$ or be local. A generator is primitive when every initial spin state converges to $\sigma$; parity-odd operators are included.

\begin{figure}[t]
\centering\includegraphics[width=\columnwidth]{figures/complete_interval_support.pdf}
\caption{Complete support versus separate summands. On five spins, $P=X_1Y_2$ and $Q=Z_4$ each fit a three-site window, but their joint span is four. The single jump $(P+Q)/\sqrt2$ has an off-diagonal $P,Q$ covariance $1/2$; the two jumps $P/\sqrt2,Q/\sqrt2$ do not. Both lists have total strength one. Overlapping permitted windows therefore do not make a coherent sum a three-site jump.}\label{fig:complete-support}
\end{figure}

For a Hermitian seed $J$, the dressed operator
\begin{equation}\label{eq:dress}
 A_J=e^{-\beta H/4}J e^{\beta H/4}
\end{equation}
satisfies $MA_J^\dagger M^{-1}=A_J$. It is generally \emph{not} Hermitian. Given a list with this reversal property, the canonical Hermitian completion is the unique solution
\begin{equation}\label{eq:sylvester}
 GM+MG=\frac{\ii}{2}[Q,M].
\end{equation}
The resulting generator is KMS symmetric; see, in particular, Lemma~9 and Theorem~10 of Ref.~\cite{DingLiLin}. In an $M$-eigenbasis,
$G_{ab}=\frac{\ii}{2}(m_b-m_a)Q_{ab}/(m_a+m_b)$, including $G_{aa}=0$.

\begin{table*}[t]
\caption{Three locality questions and their quantifiers. All chains are finite and open. The exact theorem allows an arbitrary coherent term. Both distance theorems compare against \emph{all} centered, strength-one CP maps with complete interval-local Kraus operators, without imposing thermal symmetry on the comparator.}\label{tab:scope}
\small\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{@{}p{0.15\textwidth}p{0.33\textwidth}X@{}}
\toprule
Result & Source and domain & Conclusion and scope\\
\midrule
Exact threshold, Theorem~\ref{thm:threshold} & All globally KMS-symmetric generators for~\eqref{eq:ising}; every field and bond nonzero; every $\beta>0$ & Minimum maximal complete-jump range $\lfloor N/2\rfloor+1$, attained by a primitive one-jump generator. No uniform rate or local-$G$ assertion.\\
Baseline range law, Theorem~\ref{thm:range} & Fixed $W=I/(3N)$; $N\ge3$; $2\le r<N$; $\theta\le1/(8N)$; $\epsilon\le1/4$ & $d_r=\Theta_{N,r}(\theta^{2r-2}\epsilon^r)$. Constants depend on $N,r$; the source covariance is not optimized.\\
Correlated frontier, Theorem~\ref{thm:frontier} & All real $W\succeq0$, $\Tr W=1$; $N\ge5$; $\theta\le1/(2^{32}N^5)$; $\epsilon\le1/4$; $g\ge1/(200N)$ & $d_3\ge(N-4)g\theta^4\epsilon^3/1024$. The baseline has $g\ge1/N$ and $d_3\le4096\theta^4\epsilon^3$. Not an optimization over all KMS generators.\\
\bottomrule
\end{tabularx}
\par\smallskip\footnotesize The baseline upper bound $d_3\le4096\theta^4\epsilon^3$ alone holds on the larger domain $N\ge3$, $\theta\le1/16$. The separate accepted fixed-five-spin Lean theorem is stated in Section~\ref{sec:verification}.
\end{table*}

\subsection{Noise distance and the source family}\label{sec:distance}
For approximation we specialize to
\begin{equation}\label{eq:weak}
 H_\epsilon=D+\epsilon V,
 \quad D=\sum_{j=1}^N Z_j,
 \quad V=\sum_{j=1}^{N-1}X_jX_{j+1},
\end{equation}
with inverse temperature $\theta>0$ and $0<\epsilon\le1/4$. Thus $\theta$ is the dimensionless inverse temperature after fixing the field scale. List the $3N$ onsite Pauli operators as $P_a$. Let
\begin{equation}\label{eq:seeds}
 \begin{gathered}
 W=\sum_\ell v_\ell v_\ell^T\succeq0,\qquad \Tr W=1,\\
 v_\ell\in\R^{3N},\qquad J_\ell=\sum_a v_{\ell a}P_a.
 \end{gathered}
\end{equation}
Thus each seed lies in the real span of onsite Paulis, but a seed itself may be a sum over distant sites. Positive semidefiniteness does not require entrywise nonnegative correlations. The family allows rank-deficient covariances but no multibody Pauli seed directions. Define
\begin{equation}\label{eq:source}
 \begin{split}
 A_\ell&=e^{-\theta H_\epsilon/4}J_\ell e^{\theta H_\epsilon/4},\\
 S_0&=\sum_\ell\tau(A_\ell^\dagger A_\ell),\\
 L_\ell&=A_\ell/\sqrt{S_0},\\
 \Phi_W(\rho)&=\sum_\ell L_\ell\rho L_\ell^\dagger.
 \end{split}
\end{equation}
The map depends on $W$, not on its factorization. The ordinary-trace-centered physical noise strength is
\begin{equation}\label{eq:strength}
 S=\sum_\ell\tau(L_\ell^\dagger L_\ell)=1.
\end{equation}
This is total strength, not strength per site. Fixing it removes trivial rescaling of the noise and its relaxation rate. It does not make $\Phi_W$ trace preserving, unital, or diamond-norm one.

Let $\cC_r^1$ be all completely positive (CP) maps having a finite Kraus list of centered complete operators, each supported on an interval of length at most $r$, with total strength one. Define
\begin{equation}\label{eq:distance}
 d_r(\Phi)=\inf_{\Psi\in\cC_r^1}\norm{\Phi-\Psi}_\diamond.
\end{equation}
The conventional diamond norm is the completely bounded trace norm, with arbitrary complex inputs and all finite ancillas~\cite{Watrous}. There is no factor of $1/2$. The comparison maps need not obey KMS symmetry, preserve $\sigma$, or be channels. Equation~\eqref{eq:distance} is intrinsic to the map and does not depend on how its source jumps were displayed.

Complete the source with~\eqref{eq:sylvester}, now at $(H_\epsilon,\theta)$. Put
\begin{equation}\label{eq:parent}
 \begin{aligned}
 K_W&=-\cR\cL_W\cR^{-1},\\
 \cR(A)&=e^{-\theta H_\epsilon/4}A e^{-\theta H_\epsilon/4}.
 \end{aligned}
\end{equation}
This parent is Hermitian and nonnegative on the full $4^N$-dimensional complex operator space. Its second eigenvalue, counting multiplicity from zero, is denoted $g(W)$. In particular $g=0$ when the fixed algebra is not scalar. No restriction to covariance dynamics or an even sector is made.

\section{A sharp threshold for exact jump support}\label{sec:threshold}
\begin{theorem}[Exact complete-jump threshold]\label{thm:threshold}
For~\eqref{eq:ising}, every finite $\beta>0$, and every $N\ge1$, the least maximal jump-interval length among nonzero globally KMS-symmetric generators equals the corresponding least length among primitive generators, and both equal
\begin{equation}\label{eq:threshold}
 r_{\mathrm{nonzero}}=r_{\mathrm{primitive}}
 =\lfloor N/2\rfloor+1.
\end{equation}
A single complete jump with its canonical coherent correction attains this range.
\end{theorem}
The minima include all jump representations, not only a prescribed list. The lower bound applies to arbitrary complex local jumps at all placements simultaneously. The upper construction depends on $\beta$, but has no exceptional positive temperatures. The nonzero-coupling assumption is material. No nonresonance assumption on the many-body energies is imposed. Chains with a vanishing field or bond, periodic geometry, and general nonquadratic interactions are not covered.

\subsection{Why local tails cannot cancel}
Let $\cV_r$ be the complex span of all Pauli words whose support fits an interval of length at most $r$, including the identity. For every \emph{fixed} such interval $I$, Appendix~\ref{app:obstruction} proves that
\begin{equation}\label{eq:tailmap}
 A\longmapsto P_{\cV_r^\perp}MAM^{-1}
\end{equation}
is injective on its traceless local algebra whenever $N\ge2r$. This is not injectivity on all of $\cV_r$: the Hamiltonian itself is a modularly invariant sum of local terms.

The proof uses the Jordan--Wigner representation and total positivity of a Jacobi exponential. Its compound matrices are exponentials of irreducible exclusion-path generators with nonnegative off-diagonal entries. This is classical totally positive differential-system theory, originating with Schwarz and presented by Margaliot and Sontag~\cite{MargaliotSontag}. We use its minors to control every exterior grade, including the parity-odd grades; a one-particle calculation alone would not suffice.

KMS reversal sends a jump to $ML_a^\dagger M^{-1}$. In the identity-reduced Choi block, Hamiltonian and anticommutator terms disappear. Compressing KMS symmetry to $\cV_r^\perp$ gives a sum of positive rank-one tail covariances equal to zero. Each tail must therefore vanish individually. Injectivity forces every centered jump to vanish. The remaining derivation $\ii[G,\cdot]$ is both KMS symmetric and, by stationarity, KMS skew-adjoint, so it is zero. This proves the lower half without a termwise detailed-balance assumption.

\subsection{A primitive jump at the threshold}
Let $A$ be the $2N\times2N$ matrix representing $-\beta\ad_H/2$ on Majorana coefficients. It is Hermitian and purely imaginary, with simple spectrum $\{\pm\lambda_j\}_{j=1}^N$, $\lambda_j>0$. There is a unique real monic degree-$N$ polynomial $p_N$ satisfying
\begin{equation}\label{eq:balanced}
 p_N(\lambda_j)=e^{\lambda_j}p_N(-\lambda_j).
\end{equation}
The elementary exponential-polynomial zero count used here is a standard extended-Chebyshev argument~\cite{AldazEtAl}; the relation is also a symmetric multipoint interpolation of the exponential, not a new interpolation principle.

Use the Jordan--Wigner ordering from the left boundary, with the equivalent rotated-axis convention specified in Appendix~\ref{app:obstruction}. If $c_1$ is the first Majorana, set
\begin{equation}\label{eq:optimaljump}
 L=p_N(-\beta\ad_H/2)c_1.
\end{equation}
Its coefficient vector is $p_N(A)e_1$. Tridiagonality confines it to the first $N+1$ Majoranas, and its last coefficient is nonzero. Thus its spin range is exactly~\eqref{eq:threshold}. Equation~\eqref{eq:balanced} gives $ML^\dagger M^{-1}=L$, so~\eqref{eq:sylvester} supplies a positive KMS generator.

The polynomial has no zero at any spectral node. Consequently the modular orbit of $L$ spans all Majoranas. A faithful stationary semigroup has a modularly invariant fixed algebra; the finite-dimensional fixed-point structure is described by Johnson, Ticozzi, and Viola~\cite{JohnsonTicozziViola}. Every fixed observable therefore commutes with the full modular orbit of $L$, and hence with the full spin algebra. It is scalar. KMS self-adjointness excludes other peripheral eigenvalues, proving primitivity. Appendix~\ref{app:construction} gives the details, including why the actual coherent term need not be $H$.

\section{Intrinsic locality of the onsite-Pauli source}\label{sec:range}
Write $\Phi_{\mathrm P}=\Phi_{I/(3N)}$. This baseline contains each onsite Pauli with equal seed weight. Its positive dressing and completion are instances of the established construction discussed above.

\begin{theorem}[Baseline range law]\label{thm:range}
Let $N\ge3$, $2\le r<N$, $0<\epsilon\le1/4$, and $0<\theta\le1/(8N)$. With $k=2r-2$,
\begin{align}
 d_r(\Phi_{\mathrm P})&\ge
 \frac{2(1-\theta)^3\theta^k\epsilon^r}
 {3N\,2^k(k-1)!},\label{eq:range_lower}\\
 d_r(\Phi_{\mathrm P})&\le
 \frac{160N^{r-2}(N-1)^r\theta^k\epsilon^r}
 {27(r-2)!\,r!}.\label{eq:range_upper}
\end{align}
Thus $d_r(\Phi_{\mathrm P})=\Theta_{N,r}(\theta^{2r-2}\epsilon^r)$ jointly in the stated parameters, at each fixed $N,r$.
\end{theorem}
Both chain parities are covered. The bounds are not size-uniform, and $r=1$ has a different leading pattern. At $r=N$ the distance is zero. The theorem is not asserted for arbitrary correlated $W$.

\subsection{The local positive cone}
Use normalized vectorization $\vket{A}=(I\otimes A)\ket{\Omega}$, with $\ket{\Omega}=d^{-1/2}\sum_j\ket{j}\otimes\ket{j}$, ancilla first. The nonidentity Pauli words are orthonormal coordinates for the centered Choi matrix
\begin{equation}\label{eq:choi}
 C_\Phi=\sum_a\vket{L_a}\vbra{L_a},\qquad \Tr C_\Phi=1.
\end{equation}
More explicitly, with $\alpha_{aP}=\tau(PL_a)$, our matrix-entry convention is
\[
 C_\Phi(P,Q)=\sum_a\alpha_{aP}\overline{\alpha_{aQ}}.
\]
It fixes, in particular, the signs of the complex witnesses below. Write $\operatorname{span}_{\rm int}(P,Q)$ for the length of the smallest interval containing the supports of both words.

\begin{proposition}[The interval-local noise cone]\label{prop:cone}
For $1\le r\le N$, a matrix $C$ on the nonidentity Pauli coordinates is the Choi covariance of a map in $\cC_r^1$ if and only if
\[
 \begin{gathered}
 C\succeq0,\qquad \Tr C=1,\\
 C(P,Q)=0\ \text{when }\operatorname{span}_{\rm int}(P,Q)>r.
 \end{gathered}
\]
\end{proposition}
Every $r$-local comparator has zero covariance between two Pauli words whose \emph{joint} support does not fit one $r$-site interval. Joint support, rather than the separate lengths of the words, is essential. Related covariance-support bookkeeping appears in Firanko, Goldstein, and Arad~\cite{FirankoEtAl}; their detailed-balance area-law theorem uses a different symmetry range and is not invoked as a KMS theorem here.

The diagonal instances of the zero condition exclude words of range greater than $r$. For an open chain these conditions also suffice. Indeed, the allowed window starts for any word form an interval. The compatibility graph is therefore an interval graph; each clique fits a physical window. The classical sparse-positive-matrix decomposition of Agler, Helton, McCullough, and Rodman~\cite{AglerEtAl}, with the direct elimination proof of Kakimura~\cite{Kakimura}, yields a sum of window-supported positive matrices. Factoring them gives actual complete local Kraus operators. Appendix~\ref{app:range} proves Proposition~\ref{prop:cone} by Hermitian-matrix elimination and gives a normalization-sensitive positive repair. Its sufficiency depends on open intervals.

\subsection{Why the powers are \texorpdfstring{$2r-2$ and $r$}{2r-2 and r}}
Expand a dressed onsite seed by field and bond commutators. In a covariance from the \emph{same} seed, a pair of histories reaching a joint interval longer than $r$ requires at least $r$ bond insertions. After an outward $XX$ crossing, the new frontier carries $X$; another outward crossing requires an intervening field commutator to change that frontier. The two histories together require at least $r-2$ field insertions. Hence forbidden covariances first occur at order $\theta^{2r-2}\epsilon^r$. This is a full-series selection rule, not an inference from finite Taylor data.

\begin{figure}[t]
\centering\includegraphics[width=\columnwidth]{figures/spreading_history.pdf}
\caption{One nonzero commutator history for the range-three witness, with scalar factors suppressed. A newly reached site carries $X$; the field event at site 3 changes it before the next outward bond can act. Three bonds and one field give the factor $\theta^4\epsilon^3$. This diagram illustrates the support mechanism, not the sum over histories or its coefficient $-1/96$, which Appendix~\ref{app:range} derives.}\label{fig:history}
\end{figure}

For the matching lower bound use the Pauli pair
\begin{equation}\label{eq:rangewords}
 U=Y_2,\qquad V_r=X_1Y_2Z_3\cdots Z_rX_{r+1}.
\end{equation}
Their joint support is forbidden. A Majorana exclusion-walk representation shows that all contributions to their raw covariance have the same sign. Its leading coefficient is
\begin{equation}\label{eq:leadingrange}
 \frac{(-1)^r}{2^{2r-2}(2r-3)!}.
\end{equation}
Positivity of the walk expansion prevents higher-order cancellation and proves~\eqref{eq:range_lower}.

The upper proof removes forbidden entries and adds a positive diagonal repair. It then normalizes the repaired noise by its \emph{own} strength. Elementary Pauli-map diamond bounds avoid an exponential dimension factor, while retaining the actual CP norm. In particular, a trace-one Choi matrix is not treated as a channel. The proof is in Appendix~\ref{app:range}.

\section{A rate-constrained three-site frontier}\label{sec:frontier}
The preceding selection rule does not survive arbitrary cross-site seed covariance: even $Z_1+Z_N$ has a forbidden covariance at $\theta=0$. A correlated source can also cancel particular long-support entries. To control the whole source family one needs both positivity and a rate constraint.

\begin{theorem}[Correlated onsite family]\label{thm:frontier}
Let $N\ge5$, $0<\epsilon\le1/4$, and
\begin{equation}\label{eq:smallwindow}
 0<\theta\le\frac{1}{2^{32}N^5}.
\end{equation}
For every real $W\succeq0$ with $\Tr W=1$ and $g(W)\ge1/(200N)$,
\begin{equation}\label{eq:correlatedlower}
 d_3(\Phi_W)\ge\frac{(N-4)g(W)}{1024}\,
 \theta^4\epsilon^3.
\end{equation}
The baseline has $g(I/(3N))\ge1/N$ and
\begin{equation}\label{eq:baselineupper}
 d_3(\Phi_{\mathrm P})\le4096\theta^4\epsilon^3.
\end{equation}
The noise upper bound alone holds for every $N\ge3$ and $0<\theta\le1/16$.
\end{theorem}
Define the rate-constrained infimum, without asserting an explicit optimizer,
\begin{equation}\label{eq:frontierdef}
 F_N(\gamma;\theta,\epsilon)=
 \inf_{\substack{W\succeq0,\ W\ \mathrm{real},\ \Tr W=1\\
                         g(W)\ge\gamma/N}}d_3(\Phi_W).
\end{equation}
For $1/200\le\gamma\le1$, the admissible set is nonempty and Theorem~\ref{thm:frontier} implies
\begin{equation}\label{eq:frontier}
 \frac{\gamma}{5120}\theta^4\epsilon^3
 \le F_N(\gamma;\theta,\epsilon)
 \le4096\theta^4\epsilon^3.
\end{equation}
The prefactors are independent of $N$, but the domain~\eqref{eq:smallwindow} is not. This is not a fixed-positive-temperature thermodynamic result. Neither a merely positive gap nor a gap only in an even sector substitutes for the stated full-spin rate.

\subsection{The rate forces local transverse seed mass}
At $\theta=0$, the source generator is
$\cL_0=-\tfrac12\sum_\ell\ad_{J_\ell}^2$.
For $i=3,\ldots,N-2$, let
\begin{equation}\label{eq:si}
 s_i=W_{Y_i,Y_i}+W_{Z_i,Z_i}.
\end{equation}
The tracial Rayleigh quotient on $X_i$ is $2s_i$. A full-parent perturbation estimate, retaining the canonical coherent term, gives
\begin{equation}\label{eq:gapperturb}
 \begin{aligned}
 |g(W)-g_0(W)|&\le128N^2\theta,\\
 s_i&\ge\tfrac12[g(W)-128N^2\theta].
 \end{aligned}
\end{equation}
For the baseline $g_0=4/(3N)$, explaining the natural $1/N$ rate scale under total-strength normalization. Appendix~\ref{app:rate} proves these estimates on the whole operator space.

\subsection{A positive covariance cannot cancel both witnesses}
For coordinate vectors $e_P$ in the onsite seed space, write
\[
 z_i^-=e_{Z_{i-1}}+e_{Z_i},\qquad
 z_i^+=e_{Z_i}+e_{Z_{i+1}},
\]
and set
\begin{align}
 p_i&=W_{Y_i,Y_i}+(z_i^-)^TWz_i^-+(z_i^+)^TWz_i^+,\label{eq:pi}\\
 w_i&=W_{Z_{i-1},Z_{i+1}}.\notag
\end{align}
With $z_i=e_{Z_{i-1}}+e_{Z_i}+e_{Z_{i+1}}$, the exact rank-one identity
\begin{equation}\label{eq:rankone}
 p_i+2w_i-s_i=z_i^TWz_i\ge0
\end{equation}
prevents simultaneous cancellation of two different support obstructions.

The long-support functional $F_i$ sums five covariances between onsite and four-site words. The shorter functional is
$T_i=C^{\rm raw}(Z_{i+1},X_{i-2}Y_{i-1})$.
Its two words are individually short, but their union spans four sites. The physical commutator identities are
\begin{align}
 F:=\sum_iF_i&=-\frac{\theta^4\epsilon^3}{96}\sum_i p_i+R_F,
 \label{eq:jets}\\
 T:=\sum_iT_i&=-\frac{\ii\theta\epsilon}{2}\sum_i w_i+R_T.\notag
\end{align}
Appendix~\ref{app:dual} lists all words, proves the all-size coefficient reduction, and constructs a Hermitian Choi witness of norm at most one. Its weights combine $-96\Ree F$ with $-4\theta^3\epsilon^2\Imm T$. Equation~\eqref{eq:rankone} then converts the witness into the mass in~\eqref{eq:si}.

The sum of translated witnesses requires a fresh norm bound; disjointness of five-site windows is not assumed. The long incidence matrix has row and column sums at most four, while the short pairs form a matching. Full analytic remainder estimates are uniform over all trace-one positive $W$, including parameter-dependent or singular covariances. Combining them with~\eqref{eq:gapperturb} proves~\eqref{eq:correlatedlower}.

\subsection{An actual positive local approximation}
The upper bound is constructive. For each baseline seed, sum all field orders at each interaction order. Keep the whole pure-interaction tail in a home three-site window: all $XX$ bonds commute, so that tail never leaves the seed and its immediate neighbors. The remaining omitted part requires at least three bonds and one field, and has Pauli-coefficient norm at most $6\theta^4\epsilon^3$.

Write the retained dressed vector as $A_0+U+B_1+B_2$, where $A_0$ is onsite, $U$ fits the home window, and each $B_j$ fits one of the other seed-containing three-site windows. With $p=\theta^2\epsilon$, use the three complete operators
\begin{equation}\label{eq:split}
 \begin{split}
 K_0&=\sqrt{1-2p}\,A_0+\frac{U}{\sqrt{1-2p}},\\
 K_j&=\sqrt p\,A_0+\frac{B_j}{\sqrt p},\qquad j=1,2.
 \end{split}
\end{equation}
All weights are positive on the stated domain. Boundary windows may be repeated with zero corrections. The total list has $9N$ indexed slots, not a claimed minimal Kraus rank. A direct all-ancilla estimate and the comparator's own normalization give~\eqref{eq:baselineupper}; Appendix~\ref{app:upper} supplies the constants. No thermal or channel property is assigned to this comparator.

\section{Interpretation and limits}\label{sec:scope}
Exact symmetry and approximate support are compatible in a precise sense. For every nonzero $\theta,\epsilon$, sufficiently short exact jumps cannot produce a nonzero globally KMS-symmetric generator in Theorem~\ref{thm:threshold}. Yet the noise of a particular exact generator can lie very close to nonthermal short-range noise. The comparator can be close without lying in the exact KMS class. At $N=5$, range three is already the exact threshold, but the specified baseline still has positive distance from three-site noise; this concerns its \emph{particular map}, not the existence of another local KMS generator.

The general range law identifies the first unavoidable support histories for the baseline. The correlated frontier adds a different ingredient: positivity plus a prescribed rate blocks cancellation across onsite seeds. It establishes matching parameter powers, not sharp constants, a unique optimal covariance, or a universal obstruction for arbitrary multibody-seed KMS samplers. The small explicit window is a sufficient condition for controlling the correlated-family remainders, not an identified physical threshold. The baseline upper approximation itself holds for $\theta\le1/16$, independently of $N$; the size-uniform two-sided frontier does not. Figure~\ref{fig:windows} records these different domains.

Several stronger conclusions would require additional work. The coherent term has no locality restriction in the exact threshold. The local CP approximants are not completed here into a comparison with a fully local, exactly thermal generator. No uniform mixing-time bound, circuit cost, stationary-state error, or practical sampling advantage follows from the noise distance alone. Nor do the finite-size estimates settle an infinite-volume problem. The wider strict-support cone and rate-optimization results in the underlying research form a separate kinetics question and are preserved in the companion deferred-findings note rather than used as hidden premises here.

\section{Formal and computational evidence}\label{sec:verification}
The supplied Lean 4/mathlib evidence~\cite{Lean4,Mathlib} has a specific accepted endpoint. For the literal five-spin source $W=I_{15}/15$, $0<\epsilon\le1/4$, and $0<\theta\le2^{-36}$, it establishes
\begin{equation}\label{eq:formal}
 \frac{\theta^4\epsilon^3}{800}
 \le d_3(\Phi_{\mathrm P})
 \le65536\theta^4\epsilon^3.
\end{equation}
Both sides concern the same normalized source and the general finite complex centered three-site comparator class. The norm includes all finite ancillas and complex inputs. The upper construction has 45 indexed slots and its own raw strength at least 14, versus source strength at least 15. These are not Kraus-rank or channel claims.

The accepted sources also retain selected sampler, Sylvester-completion, normalized Gibbs-stationarity, conservative full-complex gap/kernel, and open-Ising no-go foundations in their original scope. The formal no-go assumes $N\ge 2r\ge 2$ and uses a positive KMS weight proportional to $e^{-\theta H}$; a separate normalized-density wrapper for that statement was not supplied. The matching support-constrained primitive construction in Theorem~\ref{thm:threshold}, the general range law, the full correlated-covariance dual, and the all-$N$ rate-to-distance join are not claimed as accepted formal theorems. In particular, the constants and windows in~\eqref{eq:formal} are not replaced by the sharper analytic statements elsewhere in the paper.

The analytic arguments for the results outside this accepted scope are given in Appendices~\ref{app:obstruction}--\ref{app:upper}; absence of Lean coverage is not absence of a manuscript proof. Exact finite algebra and numerical checks serve a separate role: they test coefficients, support, arithmetic, and implementations, not universal theorems by extrapolation. The audit history, finite certificates, and current replay scope are described in Appendix~\ref{app:certificates}. No new scientific strengthening is incorporated in this revision.

\clearpage\onecolumn
\appendix
\numberwithin{equation}{section}
\renewcommand{\theequation}{\thesection\arabic{equation}}
\section{All-placement modular support obstruction}\label{app:obstruction}
This appendix proves the lower half of Theorem~\ref{thm:threshold}. We work in a rotated spin convention solely to keep the Jordan--Wigner signs transparent. Conjugating every site of~\eqref{eq:ising} by a Hadamard gate gives
\begin{equation}\label{eq:rotated}
 \widetilde H=\sum_jh_jX_j+\sum_jJ_jZ_jZ_{j+1}.
\end{equation}
This onsite unitary changes neither interval support, KMS symmetry, nor primitivity. All operators in this and the next appendix are in this rotated convention; conjugation back gives the theorem as stated.

\subsection{Jacobi transfer and its minors}
Put $d_{\rm M}=2N$ and
\begin{equation}\label{eq:majoranas}
 c_{2j-1}=X_1\cdots X_{j-1}Z_j,\qquad
 c_{2j}=X_1\cdots X_{j-1}Y_j.
\end{equation}
They satisfy $\{c_a,c_b\}=2\delta_{ab}I$ and generate the full spin algebra. With $\gamma_{2j-1}=h_j$ and $\gamma_{2j}=J_j$,
$\widetilde H=\ii\sum_{a=1}^{d_{\rm M}-1}\gamma_ac_ac_{a+1}$.
Let $S$ be real symmetric tridiagonal, with zero diagonal and off-diagonal entries $\beta\gamma_a$, and let $D_{\rm ph}=\diag(1,\ii,\ldots,\ii^{d_{\rm M}-1})$. Then
\begin{equation}\label{eq:jacobi}
 A=D_{\rm ph}SD_{\rm ph}^\dagger,\qquad R=e^A=D_{\rm ph}e^SD_{\rm ph}^\dagger,
 \qquad Mc_jM^{-1}=\sum_i R_{ij}c_i.
\end{equation}
Here $A^\dagger=A$, $A^T=-A$, and $\overline A=-A$. Accordingly,
\begin{equation}\label{eq:orthogonal}
 R^TR=I,\qquad \det R=1,\qquad \overline R=R^{-1}.
\end{equation}
The transfer is positive Hermitian and complex orthogonal, not unitary.

Onsite Pauli conjugations can make every nonzero field and bond positive without changing the assertion. Assume this gauge for the obstruction proof. On the ordered $p$-element subsets of $\{1,\ldots,d_{\rm M}\}$, the additive compound $S^{[p]}$ has nonnegative off-diagonal entries: an allowed move transfers one particle to an adjacent vacant site and crosses no other particle. Its exclusion graph is connected for $1\le p<d_{\rm M}$. Thus $e^{S^{[p]}}$ is entrywise strictly positive. Since
$\bigwedge^p e^S=e^{S^{[p]}}$, all ordered square minors of $e^S$ are positive, and all square minors of $R$ are nonzero after the diagonal phase gauge. At $p=d_{\rm M}$ the determinant is one. This is the classical Jacobi/compound proof of total positivity; see Theorems~6 and~8 of Ref.~\cite{MargaliotSontag}.

For a coordinate set $I$ of size $m$, let $\mathcal W=RE_I$. Nonvanishing minors give the following two consequences:
\begin{equation}\label{eq:fullspark}
 0\ne v\in \mathcal W\quad\Longrightarrow\quad |\supp v|\ge d_{\rm M}-m+1,
 \qquad
 \dim(\mathcal W\cap E_{\{1,\ldots,c\}})=\max(0,m+c-d_{\rm M}).
\end{equation}
Indeed, any $m$ prescribed zero coordinates force the coefficient vector of $v$ to vanish; the second identity is the rank of the complementary rectangular submatrix. For any other subspace $\mathcal K$ of the Majorana coefficient space, we use
\begin{equation}\label{eq:exteriorintersect}
 \bigwedge^p\mathcal W\cap\bigwedge^p\mathcal K=\bigwedge^p(\mathcal W\cap\mathcal K).
\end{equation}
To see this for arbitrary, possibly nondecomposable tensors, extend a basis of $\mathcal W\cap\mathcal K$ to a basis adapted to $\mathcal W+\mathcal K$ and compare exterior basis coefficients.

\subsection{Spin locality in each exterior grade}
Fix an $r$-site interval $I_{\rm spin}=[a,a+r-1]$. Write $\ell=2(a-1)$, $L=\{1,\ldots,\ell\}$, and $I=\{\ell+1,\ldots,\ell+2r\}$. Up to phases, its traceless local basis is
\begin{equation}\label{eq:localgrades}
 c_J\quad (\varnothing\ne J\subset I,\ |J|\ \text{even}),
 \qquad c_Lc_J\quad (J\subset I,\ |J|\ \text{odd}).
\end{equation}
The full prefix in the odd case cancels the physical Jordan--Wigner string outside the interval. Omitting it would incorrectly treat interior spin operators as boundary Majoranas. Modular conjugation preserves each exterior grade.

For an even nonempty monomial, the spin endpoints are the sites of its smallest and largest Majorana coordinates. For an odd monomial of grade $g$ supported in an interval $[b,b+r-1]$, every coordinate before $b$ is occupied and every coordinate after $b+r-1$ is vacant. Since
$g=2(b-1)+q$ with $q$ odd and $1\le q\le2r-1$, every $r$-local odd monomial obeys the necessary constraints
\begin{equation}\label{eq:oddconstraints}
 \text{coordinates above }g+2r-1\text{ are vacant},\qquad
 \text{coordinates up to }g-2r+1\text{ are occupied},
\end{equation}
with the bounds clipped to $[0,d_{\rm M}]$. Linear combinations inherit these vacancy and mandatory-factor properties.

\paragraph{Even grades.}
Let $p\ge2$ be even, and suppose a nonzero $T\in\bigwedge^p\mathcal W$, $\mathcal W=RE_I$, consists only of $r$-local output monomials. Choose the smallest coordinate $i$ appearing in a nonzero coefficient of $T$, choose such a coefficient, and contract with $p-1$ of its dual coordinate vectors, including the one at $i$. The result is a nonzero vector $v\in \mathcal W$. Its possible coordinates lie among the $r$ spin sites beginning at the site of $i$, and the $p-1$ contracted coordinates are excluded by alternation. Hence
\begin{equation}
 |\supp v|\le2r-(p-1)\le2r-1.
\end{equation}
But~\eqref{eq:fullspark}, with $m=2r$ and $N\ge2r$, gives $|\supp v|\ge2N-2r+1\ge2r+1$, a contradiction.

\paragraph{Boundary odd grades.}
At the left boundary $\ell=0$. For odd $1\le p\le2r-1$, an $r$-local output $T\in\bigwedge^p\mathcal W$ also lies in $\bigwedge^pE_{\{1,\ldots,c\}}$, where $c=p+2r-1\le4r-2<d_{\rm M}$. Equations~\eqref{eq:fullspark}--\eqref{eq:exteriorintersect} give
\begin{equation}
 T\in\bigwedge^p(\mathcal W\cap E_{\{1,\ldots,c\}}),\qquad
 \dim(\mathcal W\cap E_{\{1,\ldots,c\}})=\max(0,4r+p-1-2N)\le p-1.
\end{equation}
Thus $T=0$. Reflection in spin space proves the right-boundary case; no periodic fermionic convention is used.

\paragraph{Interior odd grades.}
Suppose the input interval touches neither boundary and has odd grade $g=\ell+p$. The prefix is filled, so its image satisfies $(Re_1)\wedge T=0$. The source suffix is vacant. Use the \emph{complex-linear algebraic} Hodge complement $*$, not the conjugate-linear Hermitian star. The identity
\begin{equation}
 *\bigl((\bigwedge^gR)T_0\bigr)
 =\det R\,(\bigwedge^{d_{\rm M}-g}R^{-T})(*T_0)
 =(\bigwedge^{d_{\rm M}-g}R)(*T_0)
\end{equation}
therefore gives $(Re_{d_{\rm M}})\wedge(*T)=0$.

A nonzero tensor lying in the exterior algebra of a coordinate hyperplane cannot have as a mandatory factor a vector with a nonzero component transverse to that hyperplane: the transverse part of its wedge product cannot cancel. If $g<d_{\rm M}-2r+1$,~\eqref{eq:oddconstraints} makes the last coordinate vacant, contradicting $(Re_1)\wedge T=0$ because $R_{d_{\rm M},1}\ne0$. If $g>2r-1$, the first coordinate is occupied, so it is vacant in $*T$; this contradicts the other relation because $R_{1,d_{\rm M}}\ne0$. Since $d_{\rm M}\ge4r$, these two cases cover every odd $g$.

The even and odd arguments prove injectivity of~\eqref{eq:tailmap} on the full complex traceless algebra of each input interval. They do not assume that an exterior tensor is decomposable, and do not infer invertibility of a compound matrix merely from positivity of its entries.

\subsection{From injectivity to the generator obstruction}
Center each jump in~\eqref{eq:GKSL}. The KMS adjoint has CP jumps $ML_a^\dagger M^{-1}$, with its remaining terms of the form $X\mapsto BX+XC$. In a superoperator coefficient representation containing the identity vector, these left/right terms vanish in the block having both indices perpendicular to the identity. This is the reduced positive jump-covariance block of the standard KMS structure~\cite{FagnolaUmanita}; the identity-compression mechanism is explicit in Lemmas~3.12--3.13 and Theorem~4.1 of Ref.~\cite{AmorimCarlen}. This compression handles the ordinary-trace gauge directly; it does not replace the state-centered special representations used in some structural references by an unstated equivalent convention. Projecting further onto $\cV_r^\perp$ gives
\begin{equation}\label{eq:tailpositive}
 0=\sum_a\vket{P_{\cV_r^\perp}ML_a^\dagger M^{-1}}
                 \vbra{P_{\cV_r^\perp}ML_a^\dagger M^{-1}}.
\end{equation}
Positivity makes each projected vector zero. Since every $L_a^\dagger$ lies in a single $r$-interval algebra, injectivity implies $L_a=0$ in the centered gauge. Unitality and KMS symmetry then give $[G,\sigma]=0$. The derivation $\ii[G,\cdot]$ is consequently KMS skew-adjoint as well as self-adjoint, and must vanish.

At $r=0$, including the $N=1$ lower-bound case, every jump is a scalar multiple of $I$ and vanishes on centering. The same derivation argument then gives $\cL=0$.

For the weaker convention that permits a $\sigma$-commuting derivation in addition to a symmetric dissipator, this reasoning excludes the dissipative part, not that added derivation. Theorem~\ref{thm:threshold} uses exact self-adjointness~\eqref{eq:kms}.

\section{A support-optimal primitive construction}\label{app:construction}
We continue in the rotated convention~\eqref{eq:rotated} and use $A$ from~\eqref{eq:jacobi}, now with arbitrary nonzero signs of the couplings. The argument does not require them to be positive.

\subsection{A balanced spectral interpolant}
The Jacobi recurrence shows that the spectrum of $S$, hence of $A$, is simple and each eigenvector has nonzero first coordinate: vanishing there propagates down every row. The alternating diagonal sign matrix anticommutes with $S$, and
\begin{equation}
 \det S=(-1)^N\prod_{j=1}^N(\beta h_j)^2\ne0.
\end{equation}
Thus the eigenvalues are $\pm\lambda_1,\ldots,\pm\lambda_N$, all distinct and nonzero.

The following elementary fact fixes both existence and cyclicity. If real polynomials $p,q$ have degrees less than $a,b$, a nonzero $p(t)-e^tq(t)$ has at most $a+b-1$ distinct real zeros. When $q\ne0$, its $a$th derivative is $-e^t(\partial_t+1)^aq$, with a nonzero polynomial of degree at most $b-1$; repeated Rolle's theorem gives the assertion. The case $q=0$ is immediate. Complex rank statements follow by applying the real result to real and imaginary parts. This is the standard zero-count ingredient from exponential-polynomial theory~\cite{AldazEtAl}.

Write $p_N(t)=t^N+\sum_{k=0}^{N-1}a_kt^k$. Conditions~\eqref{eq:balanced} form an $N\times N$ real linear system. A homogeneous solution $u$ of degree at most $N-1$ would make $u(t)-e^tu(-t)$ vanish at all $2N$ nodes $\pm\lambda_j$: the negative equations follow from the positive ones. The zero bound permits at most $2N-1$ zeros, so the system is invertible.

Moreover $p_N$ cannot vanish at a spectral node. Such a zero forces one at the opposite node. For $N=1$ that is impossible by degree. For $N\ge2$, divide by the even factor $t^2-\lambda_j^2$. The resulting degree-$(N-2)$ polynomial $u$ would satisfy the same balance relation at the remaining $2N-2$ nodes, exceeding its bound $2N-3$. Thus
\begin{equation}\label{eq:nodark}
 p_N(\lambda)\ne0\quad\text{for every }\lambda\in\operatorname{spec}(A).
\end{equation}

\subsection{Exact support and KMS completion}
Let $x=p_N(A)e_1$ and $L=\sum_i x_ic_i$. A power $A^ke_1$ is supported in its first $k+1$ coordinates. The monic term supplies
\begin{equation}\label{eq:lastcoef}
 x_{N+1}=\prod_{a=1}^N A_{a+1,a}
 =\ii^N\beta^N\prod_{a=1}^N\gamma_a\ne0.
\end{equation}
No coordinate occurs beyond $N+1$. Distinct Majorana Pauli words cannot cancel the final spin endpoint, so the complete jump has range $\lceil(N+1)/2\rceil=\lfloor N/2\rfloor+1$. Splitting its Majorana summands into independent jumps would change the CP noise; it is not the construction used here.

Since $p_N$ is real and $\overline A=-A$, $\overline x=p_N(-A)e_1$. Spectral calculus and~\eqref{eq:balanced} give
\begin{equation}
 e^A\overline x=e^Ap_N(-A)e_1=p_N(A)e_1=x.
\end{equation}
Thus $ML^\dagger M^{-1}=L$. With $Q=L^\dagger L$,~\eqref{eq:sylvester} has a unique Hermitian solution because $M>0$. For $B=-Q/2-\ii G$, that equation is equivalent to $MB^\dagger=BM$. Hence the jump map and $X\mapsto B^\dagger X+XB$ are both KMS self-adjoint, their sum is unital, and $\sigma$ is stationary. This is the standard structural completion~\cite{FagnolaUmanita,AmorimCarlen,DingLiLin}, applied to the support-constrained jump.

\subsection{Primitivity on the full spin algebra}
For every normalized eigenvector $u_\lambda$ of $A$,
$u_\lambda^\dagger x=p_N(\lambda)u_\lambda^\dagger e_1\ne0$.
The Vandermonde matrix on the distinct eigenvalues therefore shows that
$x,Ax,\ldots,A^{2N-1}x$ span the Majorana coefficient space. Equivalently, the real-time modular orbit $\sigma^{\ii t}L\sigma^{-\ii t}$ spans all $2N$ Majoranas.

We spell out the fixed-point step because replacing the actual coherent term $G$ by the target $H$ would not be valid. For a finite-dimensional unital semigroup with faithful stationary state, the fixed space $\mathcal F$ is a $*$-algebra. Applying the Schwarz identity and then the faithful stationary trace gives, for fixed $X$,
\begin{equation}
 \cL(X^\dagger X)-\cL(X^\dagger)X-X^\dagger\cL(X)
 =\sum_a[L_a,X]^\dagger[L_a,X],
\end{equation}
so $X$ commutes with all $L_a$, $L_a^\dagger$, and $G$. The mean-ergodic projection is a $\sigma$-preserving conditional expectation onto $\mathcal F$. In its finite-dimensional block decomposition, $\sigma$ factors on each matrix-algebra/noiseless-subsystem block; consequently $\sigma^{\ii t}\mathcal F\sigma^{-\ii t}=\mathcal F$. This is the faithful fixed-point structure in Theorem~2 and the following block-decomposition discussion of Ref.~\cite{JohnsonTicozziViola}.

If $X\in\mathcal F$, its modular conjugates are also fixed and commute with $L$. Equivalently $X$ commutes with every modular conjugate of $L$. Cyclicity then forces $X$ to commute with every Majorana, so $X$ is scalar. Finally, the KMS-self-adjoint generator has real spectrum, and the unital semigroup has no positive real eigenvalue. With scalar kernel all other eigenvalues are strictly negative. The trace-dual semigroup converges to the unique faithful stationary state on the entire spin algebra, including parity-odd sectors.

The construction gives no lower bound uniform in $N$, $\beta$, or the couplings. Its coherent completion can be spatially extended. Neither that support cost nor numerical conditioning of the interpolation is hidden in the one-jump statement.

\section{The baseline range-dependent distance}\label{app:range}
This appendix proves Theorem~\ref{thm:range}. The Hamiltonian and Pauli axes are now again those of~\eqref{eq:weak}. We use \emph{unweighted} baseline seeds $P_a$, $a=1,\ldots,3N$, and denote their raw strength by $S_{\rm raw}$. Normalizing them is identical to starting from $W=I/(3N)$.

\subsection{Exact characterization of interval-local noise}
For a nonidentity Pauli word with extremal occupied sites $a,b$ and $b-a+1\le r$, the admissible starts of a containing length-$r$ window are
\begin{equation}\label{eq:windowstarts}
 I_P=[\max(1,b-r+1),\ \min(N-r+1,a)]\cap\mathbb Z.
\end{equation}
Two words fit one window exactly when these intervals intersect. This is an interval graph; any clique has a common window start. Choose a vertex whose interval has smallest right endpoint. All its remaining neighbors contain that endpoint, so they form a clique. Removing vertices in this way gives a perfect elimination order.

Let $C\succeq0$ have the allowed zero pattern. In this order, a positive diagonal pivot $a>0$ with adjoining column $v$ subtracts the rank-one positive block
\begin{equation}
 \begin{pmatrix}a&v^\dagger\\v&vv^\dagger/a\end{pmatrix},
\end{equation}
supported on that vertex and its later-neighbor clique. The remaining Schur complement is positive, with no new forbidden edges since those neighbors already form a clique. A zero diagonal pivot has zero row and column by positivity. Induction decomposes $C$ into clique-supported positive matrices. This is the Hermitian version of the classical chordal decomposition~\cite{AglerEtAl,Kakimura}; the direct proof explains why real versus complex coefficients cause no problem.

Factoring the clique matrices yields complete local Kraus operators. Words outside the allowed word set have zero diagonal and hence zero row in a positive local covariance. Together with trace one, these observations prove the characterization used in Section~\ref{sec:range}. The graph is specific to open intervals. The same zero-pattern sufficiency is not asserted for periodic windows or arbitrary interaction graphs.

\subsection{A positive repair that retains the physical CP norm}
Let $C\succeq0$, $\Tr C=1$, be a centered Pauli covariance. Let $P$ project onto the words of range at most $r$, put $C_0=PCP$, and let $E$ be its incompatible off-diagonal entries. Define the entrywise absolute-sum quantities
\begin{equation}
 a=\norm{C-C_0}_{\rm ent,1},\quad b=\norm E_{\rm ent,1},\quad
 q=\Tr(C-C_0),\quad \eta=a+b,\qquad 0\le q\le a.
\end{equation}
Let $R_{ii}=\sum_j|E_{ij}|$ and $D=C_0-E+R$. The matrix $R-E$ is positive by its pairwise $2\times2$ decomposition, so $D\succeq0$. It has the allowed sparsity, and
\begin{equation}\label{eq:repairnorm}
 t=\Tr D=1-q+b.
\end{equation}
When $t>0$, $D/t$ is an actual centered local strength-one covariance by the previous subsection.

For Pauli coordinates $u,v$, the elementary map $X\mapsto P_uXP_v$ has diamond norm one. Thus $\norm{\Phi_C-\Phi_D}_\diamond\le a+2b$. Let
$\kappa=\norm{\Phi_C}_\diamond=\norm{\Phi_C^\dagger(I)}_\op$, using the standard CP norm identity~\cite{Watrous}. Independent normalization gives
\begin{equation}\label{eq:repairbound}
 \norm{\Phi_C-\Phi_{D/t}}_\diamond
 \le\frac{a+2b+\kappa|b-q|}{1-q+b}.
\end{equation}
In particular, if $\kappa\le2$ and $\eta\le1/16$, the numerator is at most $3a+4b\le4\eta$ and the denominator is at least $15/16$, so
\begin{equation}\label{eq:repairfive}
 d_r(\Phi_C)\le5\eta.
\end{equation}
No dimension-dependent Choi upper bound is substituted for this direct estimate. Nor is $\kappa$ set to one: centered strength-one CP noise is not generally a channel.

\subsection{Source normalization and all-order spreading}
Write $\norm{A}_{\pauli}=\sum_P|a_P|$ for the coefficient $\ell^1$ norm of $A=\sum_Pa_PP$. It bounds both $\norm A_\op$ and the normalized Hilbert--Schmidt norm. A nonzero $n$-fold commutator starting at one site has visited at most $n+1$ sites. At step $j$ its interval meets at most $j+1$ field terms and $j+2$ bond terms; every Pauli commutator costs at most two. Since $\epsilon\le1$,
\begin{equation}
 \norm{\ad_{H_\epsilon}^n(P_a)}_{\pauli}
 \le\prod_{j=0}^{n-1}(4j+6),\qquad
 \norm{e^{-\theta\ad_{H_\epsilon}/4}P_a}_{\pauli}
 \le\sum_{n\ge0}\frac{(3/2)_n}{n!}\theta^n=(1-\theta)^{-3/2}.
\end{equation}
In an energy basis, terms in $\tau(A_a^\dagger A_a)$ pair into coshes because the seed is Hermitian. Hence each is at least $\tau(P_a^2)=1$, and
\begin{equation}\label{eq:baselinenorm}
 3N\le S_{\rm raw}\le3N(1-\theta)^{-3},\qquad
 \norm{\Phi_{\mathrm P}}_\diamond\le(1-\theta)^{-3}.
\end{equation}
For $\theta\le1/(8N)$, $N\ge3$, the last bound is smaller than two.

For clarity, the support selection is applied before normalization. Expand both amplitudes of one \emph{same-seed} covariance in field and bond commutator histories. If their output words have joint span $L>r$, reaching their two extreme sites from the common source requires at least $L-1\ge r$ bond insertions across the pair of histories. Each first outward crossing leaves an $X$ on the new frontier. The next outward $XX$ bond commutes until a field $Z$ commutator at that site changes the frontier. Moving $d$ sites outward therefore requires at least $\max(d-1,0)$ field events. Counting both extreme excursions gives at least $L-3\ge r-2$ field events. Additional excursions, contractions of the visited support, or repeated crossings cannot reduce these first-crossing requirements.

Set $x=N\theta$ and $y=(N-1)\theta\epsilon$. One amplitude is majorized by $e^{x/2+y/2}$, and its covariance by $e^{x+y}$. Summing $3N$ seeds and dividing by $S_{\rm raw}\ge3N$, the total forbidden entrywise mass therefore satisfies
\begin{equation}\label{eq:selectionbound}
 \eta\le\left(\sum_{f\ge r-2}\frac{x^f}{f!}\right)
          \left(\sum_{b\ge r}\frac{y^b}{b!}\right)
 \le e^{x+y}\frac{x^{r-2}y^r}{(r-2)!r!}.
\end{equation}
Here $x\le1/8$, $y\le1/32$, and $e^{x+y}\le32/27$. The right-hand side is largest at $r=2$ and is at most $1/1728<1/16$. Equations~\eqref{eq:repairfive} and~\eqref{eq:selectionbound} prove~\eqref{eq:range_upper}.

The argument would be false for cross-site source covariances: an onsite sum such as $Z_1+Z_N$ can already produce a forbidden pair without any spreading. This is why the theorem keeps the independent baseline assumption.

\subsection{A fixed-sign physical lower witness}
Use the Majoranas in the original axes,
\begin{equation}
 c_{2s-1}=Z_1\cdots Z_{s-1}X_s,\qquad
 c_{2s}=Z_1\cdots Z_{s-1}Y_s,
 \qquad H_\epsilon=-\ii\sum_{j=1}^{2N-1}t_jc_jc_{j+1},
\end{equation}
where $t_j=1$ for odd $j$ and $t_j=\epsilon$ for even $j$. The coefficient action of $-\theta\ad_{H_\epsilon}/4$ is diagonally similar, with phases $(-\ii)^{j-1}$, to $(\theta/2)A_{\rm path}$, where $A_{\rm path}$ is the nonnegative weighted path adjacency. Its grade-three action is the corresponding three-particle exclusion adjacency. Let
\begin{equation}
 B=\exp\bigl((\theta/2)A_{\rm path}^{[3]}\bigr),\quad
 S_X=\{1,2,3\},\quad S_Y=\{1,2,4\},\quad T_r=\{1,3,2r+1\}.
\end{equation}
Every entry of $B$ is nonnegative. In the Hermitian Clifford convention
$\gamma_S=\ii^{|S|(|S|-1)/2}\prod_{j\in S}c_j$,
$Y_2=\gamma_{S_Y}$ and $V_r=-\gamma_{T_r}$. The only onsite seeds in grade three are $X_2,Y_2$. Their common phase factors give the exact raw covariance identity
\begin{equation}\label{eq:rawrange}
 C_{\rm raw}(Y_2,V_r)=(-1)^r
 \left(B_{S_Y,S_X}B_{T_r,S_X}
       +B_{S_Y,S_Y}B_{T_r,S_Y}\right).
\end{equation}
There is no cancellation in the parenthesis, and $B_{S_Y,S_Y}\ge1$.

The shortest exclusion walks from $S_Y$ to $T_r$ have length $k=2r-2$. One particle moves $2\to3$ once, and the last moves from $4$ to $2r+1$. These moves do not conflict. The single move can be interleaved in exactly $k$ positions among the ordered last-particle moves. Their product weight is $\epsilon^r$ with $r-2$ unit field weights. Consequently
\begin{equation}\label{eq:walklower}
 B_{T_r,S_Y}\ge\frac{k(\theta/2)^k\epsilon^r}{k!}
 =\frac{\theta^k\epsilon^r}{2^k(k-1)!}.
\end{equation}
Every local comparator has zero $Y_2,V_r$ covariance. A Hermitian two-coordinate test with phase chosen to match~\eqref{eq:rawrange} has operator norm one, so normalized maximally entangled input and trace duality imply
\begin{equation}
 d_r(\Phi_{\mathrm P})\ge2|C_{\Phi_{\mathrm P}}(Y_2,V_r)|.
\end{equation}
Dividing~\eqref{eq:walklower} by the upper bound on $S_{\rm raw}$ in~\eqref{eq:baselinenorm} proves~\eqref{eq:range_lower}. The fixed-sign expansion also proves the leading coefficient~\eqref{eq:leadingrange} without a small-remainder inference. The first values, for $r=2,3,4,5$, are $1/4,-1/96,1/7680,-1/1290240$.

\section{Full-spin rate control}\label{app:rate}
We prove~\eqref{eq:gapperturb} for every real $W\succeq0$, $\Tr W=1$. Let $h=\norm{H_\epsilon}_\op\le2N$ and $x=\theta h\le1/16$. In this appendix $S_0$ uses the trace-one covariance normalization~\eqref{eq:seeds}.

For an onsite-sum Hermitian seed, the components at different sites commute. Cauchy--Schwarz over the sites gives
\begin{equation}\label{eq:seedbudget}
 \norm{J_\ell}_\op\le\sum_{s=1}^N\norm{(v_\ell)_s}_2
 \le\sqrt N\norm{v_\ell}_2,
 \qquad \sum_\ell\norm{J_\ell}_\op^2\le N.
\end{equation}
Hermitian energy-basis pairing implies $S_0\ge\sum_\ell\tau(J_\ell^2)=1$. Dressing gives $S_0\le e^x$, and elementary exponential estimates yield
\begin{equation}\label{eq:sourcebudget}
 \norm{L_\ell-J_\ell}_\op\le2x\norm{J_\ell}_\op,
 \quad \norm{L_\ell}_\op\le2\norm{J_\ell}_\op,
 \quad \norm Q_\op\le e^xN\le2N.
\end{equation}
The Sylvester inverse can be written as an integral. Since $\lambda_{\min}(M)\ge e^{-x/2}$ and $\norm{M-I}_\op\le e^{x/2}-1$,
\begin{equation}\label{eq:Gbudget}
 \norm G_\op\le\frac{\norm{[Q,M]}_\op}{4\lambda_{\min}(M)}
 \le\frac{e^{x/2}(e^{x/2}-1)}2\norm Q_\op
 \le x\norm Q_\op\le2Nx.
\end{equation}
This avoids a Frobenius-norm cost exponential in $N$.

At $\theta=0$, $G=0$ and $\cL_0=-\frac12\sum_\ell\ad_{J_\ell}^2$. Applying~\eqref{eq:sourcebudget} to the two terms in
$L_\ell^\dagger A L_\ell-J_\ell A J_\ell$ gives a CP-part difference at most $6Nx$ in induced Hilbert--Schmidt norm. The anticommutator difference is at most $6Nx$, and~\eqref{eq:Gbudget} contributes $4Nx$. Therefore
\begin{equation}
 \norm{\cL_W-\cL_0}_{2\to2}\le16Nx,\qquad
 \norm{\cL_0}_{2\to2}\le2N.
\end{equation}
For $\cR$ in~\eqref{eq:parent},
$\norm{\cR}\norm{\cR^{-1}}\le e^x\le2$ and
$\norm{\cR^{\pm1}-I}\le x$. It follows that
\begin{equation}\label{eq:parentbound}
 \norm{K_W-K_0}_{2\to2}\le38Nx\le76N^2\theta<128N^2\theta.
\end{equation}
Both parents are Hermitian on the full operator space, so Weyl's inequality proves the first part of~\eqref{eq:gapperturb}, even when the kernel is not simple.

The tracial unit vector $X_i$ is perpendicular to $I$, and
\begin{equation}
 \langle X_i,K_0X_i\rangle_\tau
 =\tfrac12\sum_\ell\norm{[J_\ell,X_i]}_\tau^2
 =2(W_{Y_i,Y_i}+W_{Z_i,Z_i})=2s_i.
\end{equation}
Thus $g_0\le2s_i$, also when $g_0=0$, proving the second part of~\eqref{eq:gapperturb}. For the baseline, each occupied Pauli site contributes $4/(3N)$ to $K_0$, and $g_0=4/(3N)$. On~\eqref{eq:smallwindow},~\eqref{eq:parentbound} gives $g\ge1/N$.

\section{A correlated-covariance Choi dual}\label{app:dual}
This appendix proves the lower bound in Theorem~\ref{thm:frontier}. Set $m=N-4$ and let $i$ range from $3$ to $N-2$. The raw covariance of the trace-one seed family is
\begin{equation}
 C^{\rm raw}=\sum_\ell\vket{A_\ell}\vbra{A_\ell},\qquad
 C_{\Phi_W}=C^{\rm raw}/S_0.
\end{equation}
All Pauli coordinates below use the axes of~\eqref{eq:weak}.

\subsection{Physical coefficients and their support}
For each center define the three four-site words
\begin{equation}\label{eq:longwords}
 B_i^Y=X_{i-2}Z_{i-1}Y_iX_{i+1},\quad
 B_i^-=X_{i-2}Z_{i-1}Z_iX_{i+1},\quad
 B_i^+=X_{i-1}Z_iZ_{i+1}X_{i+2},
\end{equation}
and the functionals
\begin{align}
 F_i={}&C^{\rm raw}(Y_i,B_i^Y)
 +C^{\rm raw}(Z_{i-1},B_i^-)+C^{\rm raw}(Z_i,B_i^-)
 +C^{\rm raw}(Z_i,B_i^+)+C^{\rm raw}(Z_{i+1},B_i^+),\label{eq:Fexact}\\
 T_i={}&C^{\rm raw}(Z_{i+1},X_{i-2}Y_{i-1}).\label{eq:Texact}
\end{align}
Every displayed pair has joint interval length four. Each functional vanishes on every comparator in $\cC_3^1$, irrespective of its Kraus representation.

The fourth-order coefficient of a four-site amplitude has three bond events and one field event. The three words in~\eqref{eq:longwords} have, respectively, the following nonzero onsite-seed coefficients at $\theta^4\epsilon^3$:
\begin{equation}\label{eq:coefficienttable}
 \begin{array}{c|c|c}
 \text{output word}&\text{input seed(s)}&\text{coefficient for each seed}\\\hline
 B_i^Y&Y_i&-1/96\\
 B_i^-&Z_{i-1},\ Z_i&-1/96\\
 B_i^+&Z_i,\ Z_{i+1}&-1/96
 \end{array}
\end{equation}
These entries follow by expanding $\frac1{4!}(-\ad_{D+\epsilon V}/4)^4$ and using $[X,Z]=-2\ii Y$, $[Z,X]=2\ii Y$, and $[Z,Y]=-2\ii X$. At this order, an outward excursion beyond the displayed four-site interval would spend an extra bond, and cannot contribute. Thus the same coefficient calculation applies at every allowed center, not only on a five-site chain. The onsite amplitude in the other factor contributes its zeroth-order coefficient. The first-order coefficient of $X_{i-2}Y_{i-1}$ from $Z_{i-1}$ is $\ii\theta\epsilon/2$. Consequently the full-covariance sums obey~\eqref{eq:jets}, with $p_i,w_i$ exactly as in~\eqref{eq:pi}.

The remainder orders also have structural content. Producing a four-site word from any onsite seed needs at least three bond insertions. A pure-$XX$ history never leaves the home three-site window, because all bond terms commute and every initially commuting bond remains irrelevant. A four-site amplitude therefore needs at least one field event. Hence $F$ has no powers below bond degree three or total degree four. For $T$, a two-site amplitude requires at least one bond, so its bond degree is at least one. After the displayed leading terms, the total degrees are respectively at least five and two. These conclusions hold for the complete convergent series, not only its tested coefficients.

\subsection{Norm of the summed witness}
Let $B$ be the incidence operator obtained by summing $\vket u\vbra v$ over the five ordered long pairs in~\eqref{eq:Fexact}. Onsite and four-site coordinates are disjoint. Counting multiplicities, each row and column sum is at most four, so $\norm B_\op\le4$. Since the two coordinate sets are disjoint, $B+B^\dagger$ has off-diagonal block form and norm $\norm B_\op$, rather than requiring the triangle bound $2\norm B_\op$. Therefore
\begin{equation}
 \Omega_L=-\tfrac12(B+B^\dagger),\qquad
 \norm{\Omega_L}_\op\le2,\qquad
 \Tr(\Omega_L C^{\rm raw})=-\Ree F.
\end{equation}
For the short pairs let $B_S=\sum_i\vket{Z_{i+1}}\vbra{X_{i-2}Y_{i-1}}$. They form a matching between disjoint Pauli coordinate sets, so
\begin{equation}
 \Omega_S=\ii(B_S^\dagger-B_S),\qquad
 \norm{\Omega_S}_\op=1,\qquad
 \Tr(\Omega_S C^{\rm raw})=-2\Imm T.
\end{equation}
Set
\begin{equation}\label{eq:omega}
 \Omega=\frac{96\Omega_L+2\theta^3\epsilon^2\Omega_S}{193}.
\end{equation}
On~\eqref{eq:smallwindow}, its norm is at most $(192+2\theta^3\epsilon^2)/193<1$. It annihilates every local comparator. Normalized Choi trace duality, in the valid lower-bound direction, gives
\begin{equation}\label{eq:dualnorm}
 d_3(\Phi_W)\ge\left|\Tr(\Omega C^{\rm raw}/S_0)\right|.
\end{equation}
This controls overlapping translates without multiplying the norm by their number.

\subsection{Uniform analytic remainders}
Fix $W$ while estimating the coefficients. Extend the dressing synthesis map $\mathcal A(z,w)$ holomorphically in complex temperature and interaction. Define its coefficientwise reflected adjoint by
\[
 \mathcal A^\sharp(z,w):=\mathcal A(\overline z,\overline w)^\dagger,
 \qquad \widetilde C(z,w):=\mathcal A(z,w)W\mathcal A^\sharp(z,w).
\]
Both factors are holomorphic: if $\mathcal A(z,w)=\sum_{a,b}A_{ab}z^aw^b$, then $\mathcal A^\sharp(z,w)=\sum_{a,b}A_{ab}^\dagger z^aw^b$. Thus $\widetilde C$ agrees with the physical covariance for real parameters without taking a literal conjugate or real part at complex parameters.

On $|z|\le1/(2N)$, $|w|\le1$, the synthesis norm from the onsite coefficient space to normalized Hilbert--Schmidt space is at most $e^{1/2}$. Since $\norm W_1=1$, the extended covariance has trace norm at most $e<3$. The incidence bounds give $|F|<12$ and $|T|<3$ on this bidisk. Cauchy's coefficient estimate, summed using the support divisibilities just proved, yields, with
$\Delta=(1-2N\theta)(1-\epsilon)$,
\begin{equation}\label{eq:remainders}
 |R_F|\le\frac{12(2N\theta)^5\epsilon^3}{\Delta},\qquad
 |R_T|\le\frac{3(2N\theta)^2\epsilon}{\Delta}.
\end{equation}
Only trace one and positivity of $W$ entered these estimates. They are therefore uniform over all real positive covariances; a selected covariance may depend arbitrarily on the physical parameters without being an analytic path.

By~\eqref{eq:rankone}, $\sum_i(p_i+2w_i)\ge\sum_i s_i$. Also $1\le S_0\le2$. Substituting~\eqref{eq:jets} and~\eqref{eq:remainders} into~\eqref{eq:dualnorm}, using the positive leading term and bounding the negative remainder separately, gives
\begin{align}
 d_3(\Phi_W)&\ge\frac{\theta^4\epsilon^3}{193}
 \left\{\frac12\sum_i s_i
 -\frac{(36864N^5+48N^2)\theta}{\Delta}\right\}\label{eq:dualbracket}\\
 &\ge\frac{\theta^4\epsilon^3}{193}
 \left\{\frac{mg}{4}-32mN^2\theta
 -\frac{(36864N^5+48N^2)\theta}{\Delta}\right\}.\notag
\end{align}
The second line uses the full-parent rate estimate, not an even-sector gap.

For completeness, the constants are accepted by a single size-uniform arithmetic bound. The hypotheses imply $mg\ge1/1000$ and $\Delta>2/3$, while
\begin{equation}
 32mN^2\theta\le\frac{32}{25\,2^{32}},\qquad
 \frac{(36864N^5+48N^2)\theta}{\Delta}
 \le\frac{3}{2^{33}}\left(36864+\frac{48}{125}\right).
\end{equation}
The sum is strictly below
$\frac1{1000}(\frac14-\frac{193}{1024})$; the difference exceeds $4.8648\times10^{-5}$. Thus the bracket in~\eqref{eq:dualbracket} is at least $193mg/1024$, proving~\eqref{eq:correlatedlower}. Combining $(N-4)/N\ge1/5$ with the feasible baseline proves the frontier lower bound~\eqref{eq:frontier}.

\section{A positive three-window approximation}\label{app:upper}
This appendix proves~\eqref{eq:baselineupper} on the larger domain $N\ge3$, $0<\theta\le1/16$, $0<\epsilon\le1/4$. We again use unweighted baseline seeds, so the raw source strength is at least $3N$.

\subsection{Field-exact decomposition and local majorants}
For one onsite Pauli seed $P$, expand by the number of interaction commutators, retaining all field orders:
\begin{equation}
 A=e^{-\theta\ad_{D+\epsilon V}/4}P
 =A_0(\theta)+\epsilon A_1(\theta)+\epsilon^2A_2(\theta)+\cdots.
\end{equation}
Choose a home length-three window containing the source and its existing nearest neighbors. At a boundary, pad toward the chain interior. Since the bond terms commute, the entire pure-interaction evolution $e^{-\theta\epsilon\ad_V/4}P$ lies in this home window. Let $R_V$ be its interaction-degree-at-least-three tail. Allocate the Pauli coefficients of $A_2$ to a home part $A_{2,0}$ and the other two source-containing length-three windows, $A_{2,1},A_{2,2}$, giving the home window first priority. At boundaries, repeated home windows with zero assigned corrections fill the unused slots. Put
\begin{equation}\label{eq:retained}
 U=\epsilon A_1+\epsilon^2A_{2,0}+R_V,\qquad
 B_j=\epsilon^2A_{2,j},\qquad
 \widehat A=A_0+U+B_1+B_2,\qquad R=A-\widehat A.
\end{equation}
Every retained component has the indicated complete support, and all are ordinary-trace-centered. The omitted $R$ contains at least three bonds and one field. An off-home two-bond word needs at least one field.

For a prescribed field/bond sequence, the $j$th commutator meets at most $j+2$ relevant terms. Including the factor $1/4$ in each dressing commutator and $1/n!$ in the exponential gives the coefficient bound
\begin{equation}\label{eq:localmajorant}
 a_{n,k}\le\frac{n+1}{2^n}\binom nk
\end{equation}
for the Pauli coefficient norm of total degree $n$ and bond degree $k$. This is independent of $N$. With $u=\theta/2$, its fixed-bond-degree sums are
\begin{equation}
 \sum_{n\ge k}\frac{n+1}{2^n}\binom nk\theta^n
 =\frac{(k+1)u^k}{(1-u)^{k+2}}.
\end{equation}
The one- and two-bond majorants are $2u/(1-u)^3$ and $3u^2/(1-u)^4$. Removing the field-free two-bond term bounds the off-home part by $12u^3/(1-u)^5$. The mixed omitted tail obeys
\begin{equation}
 \norm R_{\pauli}
 \le\theta^4\epsilon^3\frac{5-4\theta}{(1-\theta)^2}
 \le6\theta^4\epsilon^3,
\end{equation}
by summing $(n+1)\theta^n$ for $n\ge4$. The pure-interaction tail is at most $(\theta\epsilon)^3/3$ on this domain. These estimates imply
\begin{equation}\label{eq:componentbounds}
 \begin{gathered}
 \norm A_{\pauli}<2,\qquad \norm{A_0}_{\pauli}<2,\qquad
 \norm{\widehat A}_{\pauli}<3,\\
 \norm U_{\pauli}\le4\theta\epsilon,\qquad
 \norm{B_1}_{\pauli}+\norm{B_2}_{\pauli}\le4\theta^3\epsilon^2.
 \end{gathered}
\end{equation}
In particular, retaining only a finite Taylor jet is not the source of the fourth-order guarantee: the pure-interaction tail is kept exactly, and the remainder bound controls the full vector.

\subsection{Positive splitting and direct diamond control}
Set $p=\theta^2\epsilon$. The three operators in~\eqref{eq:split} have positive weights and actual complete local supports. Write $B=B_1+B_2$ and denote a coefficient outer product by $|A\rangle\langle B|$ temporarily. The exact Gram difference is
\begin{align}\label{eq:gramdifference}
 \sum_{j=0}^2|K_j\rangle\langle K_j|
 -|\widehat A\rangle\langle\widehat A|
 ={}&\frac{2p}{1-2p}|U\rangle\langle U|
 +\frac1p\sum_{j=1}^2|B_j\rangle\langle B_j|\\
 &-|U\rangle\langle B|-|B\rangle\langle U|-|B\rangle\langle B|.\notag
\end{align}
The onsite-to-correction terms agree exactly; no negative noise weight is introduced in the comparator itself.

For any dyadic coefficient map $X\mapsto AXB^\dagger$, the all-ancilla trace-norm ideal property bounds its diamond norm by $\norm A_\op\norm B_\op$. With $q_*=\theta^4\epsilon^3$,~\eqref{eq:componentbounds} bounds the first, second, mixed, and last terms of~\eqref{eq:gramdifference} by, respectively,
\begin{equation}
 64q_*,\qquad16q_*,\qquad32q_*,\qquad16q_*.
\end{equation}
Replacing $\widehat A$ by the exact $A$ costs at most
$(\norm A_\op+\norm{\widehat A}_\op)\norm R_\op<30q_*$.
Thus the per-seed raw diamond error is less than
$(64+16+32+16+30)q_*<256q_*$. Summing all $3N$ seeds yields
\begin{equation}\label{eq:rawupper}
 \delta:=\norm{\Phi_{\rm raw}-\Psi_{\rm raw}}_\diamond
 \le3N\cdot256q_*.
\end{equation}
This is a direct map bound and carries no factor $2^N$.

Let $S_{\rm raw},T_{\rm raw}$ be the source and comparator strengths. Normalized maximally entangled input gives
$|T_{\rm raw}-S_{\rm raw}|\le\delta$.
Since $S_{\rm raw}\ge3N$ and $256q_*<1/2$, we have $T_{\rm raw}\ge S_{\rm raw}/2>0$. Also~\eqref{eq:componentbounds} gives
$\kappa=\norm{\Phi_{\rm raw}/S_{\rm raw}}_\diamond\le4$.
Normalize the comparator by its \emph{own} $T_{\rm raw}$:
\begin{equation}\label{eq:ownnormalize}
 \norm{\frac{\Phi_{\rm raw}}{S_{\rm raw}}-
        \frac{\Psi_{\rm raw}}{T_{\rm raw}}}_\diamond
 \le\frac{\delta}{T_{\rm raw}}(1+\kappa)
 \le2560q_*<4096q_*.
\end{equation}
Every complete comparator operator remains centered and interval-local after this common rescaling, and its strength is exactly one. This proves the upper bound without asserting trace preservation, KMS symmetry, or Gibbs stationarity of the comparator.

\section{Finite certificates and their role}\label{app:certificates}
\subsection{Formal coverage and provenance}
The October 21, 2026 records report successful compilation of all 114 saved modules from zero initial reuse. They also preserve an original audit failure: five source files lacked local axiom-print commands. A dedicated audit module in that same run printed the corresponding 45 declarations; a separately labelled exact-name reconciliation accepted the coverage. The supplied receipts retain both the original failure status and the derivative acceptance; not every referenced run or cache directory is included. The reported axiom prints contain only the standard foundations \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. Neither the earlier manuscript-preparation pass nor this independent AI review reran Lean or established a portable clean-machine build. In the present review, the SHA-256 hashes of all 114 saved Lean files matched the historical index; this is an integrity check, not execution of the proofs.

The fixed-five-spin endpoint in~\eqref{eq:formal} and the all-size analytic results have different hypotheses and constants. Figure~\ref{fig:windows} shows their sufficient temperature domains, including the larger domain for the baseline upper approximation alone.
\begin{figure}[htbp]
\centering\includegraphics[width=0.60\textwidth]{figures/temperature_windows.pdf}
\caption{Sufficient temperature domains, not optimal thresholds. The upper-only baseline approximation holds for $\theta\le1/16$ at every $N\ge3$; the two-sided baseline range law uses $\theta\le1/(8N)$; the correlated rate-constrained frontier uses $\theta\le1/(2^{32}N^5)$. The isolated point is the separate accepted $N=5$ Lean distance theorem, $\theta\le2^{-36}$. Its larger window at that size does not formally establish the all-$N$ frontier.}\label{fig:windows}
\end{figure}

\subsection{Finite checks and a physical certificate}

The accompanying exact checks are intended to detect transcription, convention, and implementation errors. They are not substituted for the analytic arguments. The following two examples make the distinction concrete.

The range-law coefficient in~\eqref{eq:leadingrange} was checked by two finite constructions: direct Pauli commutator jets and exclusion walks. The selected replay covers 14 covariance cases, 18 walk cases, and 33,733 support checks. The local-cone suite checks interval-graph elimination and exact positive repairs; it also includes nonchordal and normalization controls. The all-size graph and support arguments remain those of Appendix~\ref{app:range}.

For the correlated three-site argument, the replayed exact jets cover $N=5,6,7,8,9,11,13$, with 91,476 scalar covariance checks including the zeros. The summed-incidence norm is tested through $N=1024$, but its all-size bound comes from the local row/column count. The comparator suite checks 4,046 coefficient majorants, 15,561 support entries, and 704 missing-field entries. Separate validation of exported finite comparators checks 171 indexed factors at $N=5,6,8$ and rejects nine deliberately corrupted certificates. These counts describe finite tests, not theorem counts or formal coverage.

For the six-spin baseline at
\begin{equation}
 \theta=\frac{1}{2^{32}6^5},\qquad \epsilon=\frac1{100},
\end{equation}
the supplied rational physical witnesses and positive comparison certificate enclose the actual distance by
\begin{equation}\label{eq:sixspin}
 2.3136930031\times10^{-63}
 <d_3(\Phi_{\mathrm P})
 <4.4200754981\times10^{-60}.
\end{equation}
The parent estimate gives
$g\ge1610612735/7247757312>1/6$.
The distance endpoints are rigorous bounds, not an exact diamond-norm optimum. The gap is analytic, not a numerical diagonalization of the full $4096$-dimensional parent. The extraordinarily small scale illustrates the conservatism of the certified window; it is not evidence of a practically measurable separation.

The package distinguishes original evidence, the earlier November 6, 2026 editorial replays, and the present independent-review replays. Eleven selected unchanged scripts completed successfully in the present review; their logs and source hashes are retained separately. The package records which checks were not rerun. No numerical agreement, finite enumeration, or manuscript compilation enlarges the accepted Lean scope in Section~\ref{sec:verification}.

\bigskip
\section*{Research method and contributions}
Mark Gladden directed the AbPh research and its preparation for publication through EQP AI, including the selection and orchestration of AI-assisted research, criticism, and formal-verification workflows, and the scientific presentation. OpenAI models contributed substantively to hypothesis development, derivations, proof drafts, code, literature comparison, criticism, formalization, and manuscript writing. The research is therefore not described as human-only mathematical work or as merely AI-assisted copyediting.

The workflow used repeated internal criticism, reviews blinded to earlier evaluations, and independent AI reviews of literature and presentation. They were AI-based research controls, not external human peer review. In particular, the interval-cone/positive-repair organization and the rank-one simplification~\eqref{eq:rankone} entered through supplied internal blind-review analyses and are credited in the evidence map. The analytic results outside the accepted formal scope have not been independently validated by an external mathematical referee. Responsibility for the submitted claims, disclosures, and final text rests with the author.

\section*{Acknowledgments and availability}
The author acknowledges the cited researchers for the structural, approximation-theoretic, positive-matrix, and fixed-point results used here, and the contributors to Lean and mathlib. Citation implies neither participation nor endorsement. EQP AI supported the research workflow.

The companion package contains the editable manuscript, a claim-to-source map, selected analytic proofs and reproducibility scripts, the supplied accepted formal sources and receipts, and the unchanged cumulative input through DRE24. The historical and current source/version indexes identify the comparison manuscripts and access limitations. The 17 supplied full texts are retained; additional papers and a newer version are saved separately with original URLs and versions in the companion index. A public, versioned research archive remains to be deposited before submission. The formal sources require restoration and testing of their recorded historical dependency environment; no portable build is asserted by their inclusion alone.

\bibliographystyle{unsrtnat}
\bibliography{references}

\begin{thebibliography}{20}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Fagnola and Umanit{\`a}(2010)]{FagnolaUmanita}
Franco Fagnola and Veronica Umanit{\`a}.
\newblock Generators of {KMS} symmetric markov semigroups on {B(h)}, symmetry
  and quantum detailed balance.
\newblock \emph{Communications in Mathematical Physics}, 298:\penalty0
  523--547, 2010.
\newblock \doi{10.1007/s00220-010-1011-1}.
\newblock Manuscript version: arXiv:0908.0967v1.
  \href{https://arxiv.org/abs/0908.0967v1}{[source]}.

\bibitem[Amorim and Carlen(2021)]{AmorimCarlen}
{\'{E}}rik Amorim and Eric~A. Carlen.
\newblock Complete positivity and self-adjointness.
\newblock \emph{Linear Algebra and its Applications}, 611:\penalty0 389--439,
  2021.
\newblock \doi{10.1016/j.laa.2020.10.038}.
\newblock \href{https://par.nsf.gov/servlets/purl/10250627}{[author
  manuscript]}.

\bibitem[Ding et~al.(2025)Ding, Li, and Lin]{DingLiLin}
Zhiyan Ding, Bowen Li, and Lin Lin.
\newblock Efficient quantum {Gibbs} samplers with {Kubo--Martin--Schwinger}
  detailed balance condition.
\newblock \emph{Communications in Mathematical Physics}, 406:\penalty0 67,
  2025.
\newblock \doi{10.1007/s00220-025-05235-3}.
\newblock Manuscript version: arXiv:2404.05998v5 (2024).
  \href{https://arxiv.org/abs/2404.05998v5}{[source]}.

\bibitem[Chen et~al.(2025)Chen, Kastoryano, and
  Gily{\'e}n]{ChenKastoryanoGilyen}
Chi-Fang Chen, Michael~J. Kastoryano, and Andr{\'a}s Gily{\'e}n.
\newblock An efficient and exact noncommutative quantum {Gibbs} sampler.
\newblock arXiv:2311.09207v2, 2025.
\newblock Version of 14 October 2025.
  \href{https://arxiv.org/abs/2311.09207v2}{[source]}.

\bibitem[Hahn et~al.(2026)Hahn, Sweke, Deshpande, and Shtanko]{HahnEtAl}
Dominik Hahn, Ryan Sweke, Abhinav Deshpande, and Oles Shtanko.
\newblock Efficient quantum {Gibbs} sampling with local circuits.
\newblock \emph{PRX Quantum}, 7:\penalty0 020314, 2026.
\newblock \doi{10.1103/m5zb-z4nn}.
\newblock Manuscript version: arXiv:2506.04321v2.
  \href{https://arxiv.org/abs/2506.04321v2}{[source]}.

\bibitem[Kim(2026)]{Kim}
Leeseok Kim.
\newblock Rapid mixing of quantum spin chains at any finite temperature.
\newblock arXiv:2610.01190v1, 2026.
\newblock \href{https://arxiv.org/abs/2610.01190v1}{[source]}.

\bibitem[Chen and Ding(2026)]{ChenDing}
Hongrui Chen and Zhiyan Ding.
\newblock Spectral analysis beyond the spectral gap: Rapid mixing of quantum
  {Gibbs} samplers in one dimension.
\newblock arXiv:2610.05848v1, 2026.
\newblock Version of 5 October 2026.
  \href{https://arxiv.org/abs/2610.05848v1}{[source]}.

\bibitem[Yi et~al.(2026)Yi, Takahashi, and Zhou]{YiEtAl}
Changhao Yi, Jun Takahashi, and Cunlu Zhou.
\newblock Modular-annihilator parent hamiltonians for purified {Gibbs} states:
  Spectral design and controlled approximation.
\newblock arXiv:2608.30272v1, 2026.
\newblock \href{https://arxiv.org/abs/2608.30272v1}{[source]}.

\bibitem[Tupkary et~al.(2023)Tupkary, Dhar, Kulkarni, and
  Purkayastha]{TupkaryEtAl}
Devashish Tupkary, Abhishek Dhar, Manas Kulkarni, and Archak Purkayastha.
\newblock Searching for {Lindbladians} obeying local conservation laws and
  showing thermalization.
\newblock \emph{Physical Review A}, 107:\penalty0 062216, 2023.
\newblock \doi{10.1103/PhysRevA.107.062216}.
\newblock Manuscript version: arXiv:2301.02146v2 (2024 revision).
  \href{https://arxiv.org/abs/2301.02146v2}{[source]}.

\bibitem[Carlen et~al.(2025)Carlen, Huse, and Lebowitz]{CarlenHuseLebowitz}
Eric~A. Carlen, David~A. Huse, and Joel~L. Lebowitz.
\newblock Stationary states of boundary-driven quantum systems: some exact
  results.
\newblock \emph{Physical Review A}, 111:\penalty0 012210, 2025.
\newblock \doi{10.1103/PhysRevA.111.012210}.
\newblock Manuscript version: arXiv:2408.06887v2 (2024).
  \href{https://arxiv.org/abs/2408.06887v2}{[source]}.

\bibitem[Scandi and Alhambra(2026)]{ScandiAlhambra}
Matteo Scandi and {\'A}lvaro~M. Alhambra.
\newblock Thermalization in open many-body systems and {KMS} detailed balance.
\newblock \emph{Physical Review X}, 16:\penalty0 011040, 2026.
\newblock \doi{10.1103/sfp3-3sqf}.
\newblock Manuscript version: arXiv:2505.20064v2 (13 November 2025; corrected
  Lamb-shift treatment). \href{https://arxiv.org/abs/2505.20064v2}{[source]}.

\bibitem[Watrous(2009)]{Watrous}
John Watrous.
\newblock Semidefinite programs for completely bounded norms.
\newblock \emph{Theory of Computing}, 5\penalty0 (11):\penalty0 217--238, 2009.
\newblock \doi{10.4086/toc.2009.v005a011}.
\newblock \href{https://theoryofcomputing.org/articles/v005a011/}{[source]}.

\bibitem[Margaliot and Sontag(2018)]{MargaliotSontag}
Michael Margaliot and Eduardo~D. Sontag.
\newblock Revisiting totally positive differential systems: A tutorial and new
  results.
\newblock arXiv:1802.09590v2, 2018.
\newblock Theorem 6 and its attribution to Schwarz.
  \href{https://arxiv.org/abs/1802.09590v2}{[source]}.

\bibitem[Aldaz et~al.(2008)Aldaz, Kounchev, and Render]{AldazEtAl}
J.~M. Aldaz, O.~Kounchev, and H.~Render.
\newblock Bernstein operators for exponential polynomials.
\newblock arXiv:0805.1618v1, 2008.
\newblock \href{https://arxiv.org/abs/0805.1618v1}{[source]}.

\bibitem[Johnson et~al.(2016)Johnson, Ticozzi, and Viola]{JohnsonTicozziViola}
Peter~D. Johnson, Francesco Ticozzi, and Lorenza Viola.
\newblock General fixed points of quasi-local frustration-free quantum
  semigroups: from invariance to stabilization.
\newblock arXiv:1506.07756v2, 2016.
\newblock \href{https://arxiv.org/abs/1506.07756v2}{[source]}.

\bibitem[Firanko et~al.(2024)Firanko, Goldstein, and Arad]{FirankoEtAl}
Raz Firanko, Moshe Goldstein, and Itai Arad.
\newblock Area law for steady states of detailed-balance local {Lindbladians}.
\newblock \emph{Journal of Mathematical Physics}, 65\penalty0 (5):\penalty0
  051901, 2024.
\newblock \doi{10.1063/5.0167353}.
\newblock Manuscript version: arXiv:2212.10061v2 (2023).
  \href{https://arxiv.org/abs/2212.10061v2}{[source]}.

\bibitem[Agler et~al.(1988)Agler, Helton, McCullough, and Rodman]{AglerEtAl}
Jim Agler, J.~William Helton, Scott McCullough, and Leiba Rodman.
\newblock Positive semidefinite matrices with a given sparsity pattern.
\newblock \emph{Linear Algebra and its Applications}, 107:\penalty0 101--149,
  1988.
\newblock \doi{10.1016/0024-3795(88)90240-6}.
\newblock \href{https://doi.org/10.1016/0024-3795(88)90240-6}{[source]}.

\bibitem[Kakimura(2010)]{Kakimura}
Naonori Kakimura.
\newblock A direct proof for the matrix decomposition of chordal-structured
  positive semidefinite matrices.
\newblock \emph{Linear Algebra and its Applications}, 433\penalty0
  (4):\penalty0 819--823, 2010.
\newblock \doi{10.1016/j.laa.2010.04.012}.
\newblock Author preprint: METR 2009--13, April 2009 (longer report title).
  \href{https://www.math.keio.ac.jp/~kakimura/papers/METR09-13.pdf}{[source]}.

\bibitem[de~Moura and Ullrich(2021)]{Lean4}
Leonardo de~Moura and Sebastian Ullrich.
\newblock The {Lean 4} theorem prover and programming language.
\newblock In \emph{Automated Deduction---CADE 28}, pages 625--635, 2021.
\newblock \doi{10.1007/978-3-030-79876-5_37}.
\newblock \href{https://lean-lang.org/papers/lean4.pdf}{[source]}.

\bibitem[{The mathlib Community}(2020)]{Mathlib}
{The mathlib Community}.
\newblock The {Lean} mathematical library.
\newblock In \emph{Proceedings of the 9th ACM SIGPLAN International Conference
  on Certified Programs and Proofs}, pages 367--381, 2020.
\newblock \doi{10.1145/3372885.3373824}.
\newblock Manuscript version: arXiv:1910.09336v2.
  \href{https://arxiv.org/abs/1910.09336v2}{[source]}.

\end{thebibliography}
\end{document}